\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,microtype}
\usepackage[letterpaper,margin=1.08in,headheight=14pt]{geometry}
\usepackage{xcolor}
\usepackage[colorlinks,allcolors=blue!50!black,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={The Graded Quotients of Wild Ramification and Their Metabelian Realization},pdfauthor={Xuyang Peng}}
\newtheorem{main}{Theorem}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\numberwithin{equation}{section}
\newcommand{\Fp}{\mathbf F_p}
\newcommand{\Fbar}{\overline F}
\newcommand{\Q}{\mathbf Q}
\newcommand{\Z}{\mathbf Z}
\newcommand{\OK}{\mathcal O_K}
\newcommand{\m}{\mathfrak m}
\newcommand{\Om}{\Omega^1}
\newcommand{\wi}{\widetilde d}
\newcommand{\dl}{d\log}
\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\rsw}{\operatorname{rsw}}
\newcommand{\cf}{\operatorname{char}}
\newcommand{\res}{\operatorname{res}}
\newcommand{\im}{\operatorname{im}}
\newcommand{\den}{\operatorname{den}}
\newcommand{\lcm}{\operatorname{lcm}}
\newcommand{\T}{\mathcal T}
\newcommand{\cO}{\mathcal O}
\newcommand{\sep}{\mathrm{sep}}
\newcommand{\abs}{\mathrm{ab}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\ind}{\mathbf 1}
\title{The Graded Quotients of Wild Ramification\\and Their Metabelian Realization}
\author{Xuyang Peng}
\date{}

\begin{document}
\maketitle
\begin{abstract}
Let $K$ be a complete discretely valued field of residue characteristic $p>0$,
with arbitrary residue field. We prove that the refined Swan conductor
and the nonlogarithmic characteristic form on the absolute ramification
grades of Abbes and Saito are surjective. Every geometric form occurs
already in the quotient in which wild inertia is metabelian. Derived
length two is optimal. We determine which forms survive after each
iteration of the Frattini subgroup of wild inertia. In mixed characteristic
the logarithmic grades after $d\ge2$ iterations are preserved in full
below $dpv_K(p)/(p-1)$ and vanish at and above this value.
We also give an exact tame base change formula for the ordinary groups
and determine the least ranks realizing the possible pairs of breaks
when the wild image is elementary abelian.
\end{abstract}

\section{Introduction}

For a wildly ramified finite Galois extension, the last ramification group carries
more information than the value of the last break. Its characters
give differential forms, and these record how the extension responds
to a displacement of the base. Passing to the absolute Galois group
leads to an inverse question. At a given break over a fixed field,
which forms can one prescribe? Xiao and Zhukov ask whether every
form occurs, for both upper numberings \cite[Question 6.2.3]{XZ}.
We answer both questions and determine how far one can restrict
the wild Galois groups used to realize the forms.

\subsection{The two graded groups}

Let $K$ be complete for a discrete valuation $v$, normalized by
$v(\pi)=1$ for a uniformizer $\pi$. Write $F$ for its residue field,
of characteristic $p>0$. Fix an algebraic closure, with residue field
$\Fbar$, and use the extension of $v$ to form the lines
\[
 D_t=D_t(K)=\{x:v(x)\ge t\}/\{x:v(x)>t\},\qquad t\in\Q.
\]
We use multiplication to identify $D_t\otimes_{\Fbar}D_u$ with $D_{t+u}$.
For the absolute Galois group $G_K$ put
\[
 L^a=L_K^a=G^a_{K,\log},\qquad N^b=N_K^b=G^b_K,\qquad
 P=L^{0+}=N^{1+}.
\]
These are the logarithmic and ordinary (nonlogarithmic) upper groups
of Abbes and Saito \cite{AS1,AS2} and the wild inertia group.
A superscript $r+$ denotes the closed right limit.
Throughout, $a>0$ and $b>1$ are rational unless otherwise indicated.
Denote continuous $\Fp$-duality by $\vee$, and put
\[
 A_a=(L^a/L^{a+})^\vee,\qquad B_b=(N^b/N^{b+})^\vee .
\]
We use the following two spaces of differentials
\[
 M_K=\Om_F(\log),\qquad \T_K=H_1(L_{\Fbar/\OK}),
\]
where $L_{\Fbar/\OK}$ denotes the cotangent complex. We write
$\Om_F=\Om_{F/\Fp}$. The residue and cotangent sequences are
\begin{align}
 0&\longrightarrow\Om_F\longrightarrow M_K\xrightarrow{\res}F
       \longrightarrow0, \label{eq:logseq}\\
 0&\longrightarrow D_1\longrightarrow\T_K
       \longrightarrow\Om_F\otimes_F\Fbar\longrightarrow0.
       \label{eq:ordseq}
\end{align}
The symbol $\dl\pi$ splits \eqref{eq:logseq}. Logarithmic symbols
are additive on products, and $\dl u=d\bar u/\bar u$ for a unit $u$.

\begin{main}\label{main:iso}
The canonical injections are $G_K$-equivariant isomorphisms of
additive groups
\[
 \rsw:A_a\xrightarrow{\ \sim\ } M_K\otimes_F D_{-a},
 \qquad
 \cf:B_b\xrightarrow{\ \sim\ } \T_K\otimes_{\Fbar}D_{-b}.
\]
\end{main}

The first map is the geometric refined Swan conductor. The second
is Saito's characteristic form. In equal characteristic the second
target identifies with $\Om_{\OK/\Fp}\otimes_{\OK}D_{-b}$.
We give the comparison needed for Xiao's refined Artin map
in Appendix~\ref{sec:xiao}.

The quantifier on the coefficients matters. Even one direction with
multipliers in $\Fbar$ gives a large discrete $\Fp$-space. For example,
over an imperfect $F$, a character of $P$ extending to a rank-one
character after tame base change can only give separable coefficients
on a logarithmic grade in a tame trivialization. Proving that the
image spans over $\Fbar$ would leave this restriction undetected.

\subsection{How much of wild inertia is needed?}

Use closed derived subgroups, so $P'=\overline{[P,P]}$ and
$P''=\overline{[P',P']}$. All filtrations on quotients are image
filtrations.

\begin{main}\label{main:meta}
The projection $G_K\to G_K/P''$ induces isomorphisms on every
logarithmic grade at $a>0$ and every ordinary grade at $b>1$.
In $G_K/P'$ the logarithmic grade at $a$ vanishes whenever
$p\mid\den(a)$, where $\den$ denotes reduced denominator.
Thus two is the least uniform derived length of wild inertia
preserving all these grades.
\end{main}

In particular, when $p\mid\den(a)$ the entire logarithmic grade comes
from $P'/P''$ with the filtration induced by intersection with $L^a$.
Thus a character at such a slope can be detected on the commutator
subgroup even though the wild abelian quotient loses the whole grade.

For a pro-$p$ group $H$ set $\Phi H=\overline{H^p[H,H]}$.
Killing $\Phi^d P$ allows $d$ successive elementary abelian layers
in wild inertia. Write $A_a(d)\subset A_a$ and $B_b(d)\subset B_b$
for the resulting graded duals, embedded by inflation. Put
\[
 E=v(p),\qquad C=\frac{pE}{p-1},
 \qquad E=C=\infty\ \text{in equal characteristic}.
\]

\begin{main}\label{main:phi}
For every integer $d\ge2$,
\[
 A_a(d)=
 \begin{cases} A_a & a<dC,\\ 0 & a\ge dC,\end{cases}
 \qquad
 B_b(d)=
 \begin{cases}
 B_b & b<dC,\\
 D_{1-b} & dC\le b<dC+1,\\
 0 & b\ge dC+1 .
 \end{cases}
\]
Here $D_{1-b}=D_1\otimes D_{-b}$ is the line from \eqref{eq:ordseq}.
\end{main}

Thus in equal characteristic two elementary abelian layers suffice
at every break. In mixed characteristic the cutoff is strict, even
after taking the inverse limit of finite quotients. We give the
different answer for $d=1$ in Sections~\ref{sec:first}--\ref{sec:ranks}.

\subsection{The relation between the numberings}

The maps induced by $N^{a+1}\subset L^a\subset N^a$ give an
exact sequence on duals, alternating the residue map and the
cotangent projection. We determine the pairs of characters on the
two last groups of a common finite quotient. In particular, for
imperfect $F$ every rational pair
\[
 0<a,\qquad 1<b,\qquad a\le b\le a+1
\]
occurs as the two breaks of an irreducible finite-image complex
representation of $G_K/P''$.

There is also a group formula for a finite tame extension $T/K$
of ramification index $e$. For $t>1$ it reads
\begin{equation}\label{eq:introchange}
 N_T^t=L_K^{t/e}N_K^{1+(t-1)/e}.
\end{equation}
It sends a pair of wild breaks $(a,b)$ to
$(ea,\max\{ea,1+e(b-1)\})$. The proof of \eqref{eq:introchange}
in Section~\ref{sec:change} uses only the established injections
and their compatibility.

Already in the first Frattini quotient one sees a cost for realizing
inseparable coefficients. Suppose $F$ is imperfect and fix lifts
of a $p$-basis and a uniformizer. Among finite-image irreducible
complex representations with elementary abelian wild image, the
least rank for which an ordinary weight form needs a coefficient
of inseparability exponent $j\ge1$ over $F^{\sep}$ in these coordinates
is $p^j-1$. At this rank one can take $a=b=p^j/(p^j-1)$. We prove this together with a least-rank formula for
each admissible pair.

\subsection{Earlier work and method}

Abbes and Saito constructed the filtrations and the geometric
coverings attached to their grades \cite{AS1,AS2}. Saito proved
the exponent and characteristic-form theorems for the log grades in
\cite{S09,S12}, and constructed the ordinary injection for arbitrary
residue fields of positive characteristic in \cite{S23}. The cotangent complex in this
last construction retains a uniformizer direction even over an
absolutely unramified mixed-characteristic field. In \cite{Schar}
he characterizes the ordinary filtration by its classical value
and compatibility with tangentially dominant extensions. We use
that compatibility twice, to bound the log break at fixed wild
order and to calculate the ordinary break of a wild character.
Xiao's work
\cite{Xiao} obtains the equal-characteristic injections through
differential modules. Xiao and Zhukov record the logarithmic
isomorphism for perfect residue fields as folklore \cite{XZ}.

The distinction between an absolute grade and the grade of an
abelian quotient is central here. Kato and Saito \cite{KS} identify
the geometric and cohomological Swan conductors and their refinements
for abelian characters. Kato, Leal and Saito \cite{KLS} lift the
refined conductor of a one-dimensional representation to a thicker
valuation quotient. Here we keep the leading term and vary the
wild quotient in which it is realized. Yatagawa \cite{Yat} treats the abelianized
ordinary filtration in equal characteristic. Ooe \cite{Ooe} proves
rationality and integrality results for rank-one characteristic
forms and gives the comparison diagrams we will use. Our calculations
in the first layer allow characters of wild inertia which need only
extend over a tame field. We keep the ordinary numbering of the
original field. In the classical local-field case, the elementary
abelian filtrations over a fixed field are described explicitly by
Dalawat \cite{Dal1,Dal2}. For finite residue fields Koch
\cite[\S3, Theorem 11 in the preprint]{Koch} computes the jumps
and orders of ramification groups in two-step towers of Lubin--Tate
extensions. We include the short local class field theory argument
for metabelian realization over finite residue fields at the end
of Section~\ref{sec:meta}. The general construction must also
produce residue differentials and arbitrary inseparable coefficients.

The main construction starts with a displacement of the base of
valuation $r$. We pass it through a sequence of equations. At each
step we prescribe the drop in valuation of the displacement and
keep the nonlinear terms strictly smaller in norm than the linear
one. Large powers of $p$ make this possible even when $r$ is much
larger than $E$. We impose a second inequality on each step to
force all nonzero wild displacements of a root to have one valuation.
This puts the step in one elementary abelian layer. A final
degree-$p$ equation turns the displacement into an Artin--Schreier
cover of the special fibre. Independent residue extensions, or
$p$th powers in a residue chart, supply arbitrary geometric
multipliers without contributing to this displacement.

The key extra requirement for a residue differential is to split
the ordinary tubes as well. Their uniformizer coordinate can move
by a relative amount of valuation almost one less than the prescribed
order. We choose the first drop in the residue construction to
absorb this difference. This gives the ordinary isomorphism without
computing ordinary characteristic forms in a nonminimal chart.
For Theorem~\ref{main:meta} at large mixed-characteristic slopes
we replace the final degree-$p$ step by one Kummer equation of high
degree. Its integral chart and its $p$-sheeted components are treated
in Section~\ref{sec:meta}.

\section{Ramification theory used in the proof}\label{sec:input}

\subsection{Groups, forms and finite quotients}

We recall the precise inputs, using the numbering of the arXiv
versions for \cite{S23,Xiao}. We use the compatibility with finite
quotients, rational breaks in finite extensions, and
\begin{equation}\label{eq:interlace}
 N_K^{a+1}\subset L_K^a\subset N_K^a
\end{equation}
from \cite{AS1} and \cite[Lemma 5.3]{AS2}. The same inclusions
hold for right limits. For perfect residue fields $N_K^{a+1}=L_K^a$
is the classical upper group at $a$. Under a finite tame extension
of index $e$ the positive log groups satisfy $L_T^{ea}=L_K^a$.
Both filtrations have the usual inclusion under base change of
index $e$, with the index upstairs multiplied by $e$
\cite[\S4.3]{KS}. We use in particular the equality for unramified
extensions. Wild inertia acts trivially on the graded lines $D_t$.
Indeed this holds for tame denominators, and it follows for every
$t$ by taking a $p$-power. The residue field of the separable
closure is $\Fbar$, and all rational valuations occur there. For
instance $X^n+\pi X+\pi$ is separable Eisenstein for $n>1$.

The grades in question are elementary abelian pro-$p$ groups and
$P$ centralizes them \cite[Theorem 5.12]{AS2},
\cite[Theorems 1 and 2]{S12}, \cite[Corollary 4.3.4]{S23}.
For the log form we use \cite[Theorem 1.24]{S09} and
\cite[Theorem 2]{S12} in the geometric case, and the general
construction in \cite[Proposition 3.3, (3.5) and Remark 3.4]{Ooe}.
For the ordinary form we use \cite[(4.19)--(4.21)]{S23}. Both
injections commute with the natural Galois actions. The action
on characters is by precomposition with inverse conjugation.

A character of a closed subgroup of a profinite group with finite
target factors through the image of the subgroup in some finite
quotient. Indeed one can take an open normal subgroup whose
intersection with the given subgroup lies in the kernel. For a
graded character we apply this observation after dividing out the
right limit. It works equally well in any of our prescribed
quotients.

For a finite Galois extension of last log break $a$, the tensor
of \cite[(4.14)--(4.15)]{KS} gives the refined Swan form by pairing
with any character of the last group. By \cite[Lemma 4.10(2)]{KS},
if this tensor has nonzero image on extending the base by index
$e$, the compositum has last log break $ea$ and the transported
forms are the forms of the restricted characters. In this statement
$D_t(K)$ maps to $D_{et}$ upstairs. One surviving pairing suffices
for compatibility of all pairings. In particular, over a tame field
the map on logarithmic differentials is an isomorphism after scalar
extension, so all pairings are transported.

\subsection{Cotangent coordinates and comparison}

For $u\in\OK$ write $\wi u\in\T_K$ for Saito's element
\cite[(1.9)]{S23}. It projects to $d\bar u$, and $\wi\pi$ is the
image of $[\pi]_1$ in \eqref{eq:ordseq}, where brackets indicate
an initial term. These elements for a uniformizer and lifts of a
$p$-basis give a basis of $\T_K$. We use the product rule and the
addition formula of \cite[Lemma 1.1.4]{S23}
\begin{align}
 \wi(uv)&=\bar u\,\wi v+\bar v\,\wi u,\notag\\
 \wi(u+v)&=\wi u+\wi v+
 \sum_{i=1}^{p-1}\frac{\bar u^{i/p}\bar v^{(p-i)/p}}{i!(p-i)!}\,\wi p .
 \label{eq:add}
\end{align}
In particular a change of lift by $\pi v$ adds $\bar v\,\wi\pi$.

We often pass to a complete extension $D/K$ of index one with
perfect residue field such that $\T_K\to\T_D$ is injective on
elements. Saito constructs it in \cite[Proposition 1.1.10]{S23}.
For lifts $u_i$ of a $p$-basis one adjoins independent variables
$X_i$ of Gauss valuation zero, and then compatible $p$-power roots
of $X_i$ and $u_i-X_i\pi$, and completes. The images of $\wi u_i$
are $\bar X_i\wi\pi$. The corresponding map on symmetric algebras
is injective. This tangential dominance preserves all ordinary
groups of index $>1$ in every finite Galois extension
\cite[Corollary 4.2.5(1)]{S23}. Hence the absolute maps
$N_D^b\to N_K^b$ are onto, by compactness. The use of a generic
extension with perfect residue field in ordinary conductor problems
goes back to Borger \cite{Bor1,Bor2}.

Use compatible Artin--Schreier signs as in \cite[\S4]{Ooe}. We
write $Q_b:B_b\to A_b$ and $R_a:A_a\to B_{a+1}$ for restriction.
The first map is given on forms by
\begin{equation}\label{eq:Q}
 \T_K\otimes D_{-b}\longrightarrow\Om_F\otimes D_{-b}
       \lhook\joinrel\longrightarrow M_K\otimes D_{-b}.
\end{equation}
Here and below the tensor products over $F$ or $\Fbar$ are determined
by the spaces in \eqref{eq:logseq}--\eqref{eq:ordseq}. Indeed take a
finite quotient killing $N^{b+}$ and apply \cite[Proposition 4.4]{Ooe}.
Over a perfect residue field $R_a$ is the identification of the two
grades given on forms by
\begin{equation}\label{eq:R}
 M_K\otimes D_{-a}\xrightarrow{\res}D_{-a}
   = D_1\otimes D_{-a-1}\lhook\joinrel\longrightarrow\T_K\otimes D_{-a-1}
\end{equation}
by \cite[Proposition 4.2 and Lemma 4.3]{Ooe}. We will establish
\eqref{eq:R} for arbitrary $F$ after constructing the uniformizer
forms. This order avoids assuming equality of the two last groups
in a finite quotient over $K$.

\section{Reading a character from a tube}\label{sec:tubes}

We give the chart description used throughout the constructions.
The base has two kinds of coordinates. The residue coordinates have
the same radius in both numberings. The radius for the uniformizer
is relative in the logarithmic tube and absolute in the ordinary
tube. We will need splitting in both, but will read characters
directly only from logarithmic tubes.

\subsection{Charts and the two radii}

Suppose first that $F$ is finitely generated over $\Fp$. Take
unit lifts $u_1,\dots,u_f$ of a separating transcendence basis
of $F/\Fp$. As coefficient DVR take $R=\Z_p$ in mixed
characteristic and $R=\Fp[[\pi]]$ in equal characteristic, with
trivial log structure in either case. Start with $R[U_1,\dots,U_f,T]$
localized at $(\m_R,T)$, take the \'etale residue extension to $F$,
and complete. Give this chart the log structure of $T=0$.
Evaluation sends $U_i$ to $u_i$ and $T$ to $\pi$. Even when
$\pi=p$, the chart variable $T$ moves independently of the
coefficient $p$.

For a finite separable field $V/K$ we use a chart of the same
kind over $R$, with residue field that of $V$, and divisor parameter
$\tau$ evaluating to a uniformizer of $V$. We allow implicit unit
variables solved by an invertible Jacobian at the closed point.
A map from the base chart must commute with evaluation and take
$T$ to $U\tau^e$ for a unit $U$ and $e=e(V/K)$. Thus both
evaluation homomorphisms are onto, by successive approximation
using residues and a uniformizer. Each has a regular kernel of
codimension one since it maps a regular local ring of dimension
two onto a DVR. These are objects and a morphism of
\cite[Definition 5.4 and Lemma 5.5]{AS2}.

Let $\eta$ have valuation $t>0$ in a finite separable extension.
Over a sufficiently large such field use a closed unit polydisc
with coordinates $A_i,B$. A prime indicates moving coordinates.
The two base tubes are
\begin{align}
 U'_i=u_i+\eta A_i,\qquad
 T'&=\pi(1+\eta B) &&\text{(logarithmic)},\label{eq:logdisc}\\
 U'_i=u_i+\eta A_i,\qquad
 T'&=\pi+\eta B &&\text{(ordinary, $t>1$)}.\label{eq:orddisc}
\end{align}
In either case we take the analytic inverse image in the upstairs
chart, on the branches specified by the residue point.

\begin{lemma}\label{lem:tube}
These inverse images are the corresponding tubes of $V/K$,
finite flat of degree $[V:K]$ over the indicated disc.
If the inverse image splits into that many copies of the disc at
every rational $t>r$, the group $L^{r+}$, respectively $N^{r+}$,
acts trivially on the embeddings of $V$.

Suppose this splitting holds in the logarithmic case and at $t=r$
the geometric reduction has a component over the base given by
\begin{equation}\label{eq:AS}
 Y^p-Y=\ell(A_1,\ldots,A_f,B)
\end{equation}
for a nonzero linear form $\ell$. Then $\ell$ is realized by a
character of the image of $L^r$ in the Galois closure. The coordinates
$A_i,B$ evaluate $d\bar u_i,\dl\pi$ in units of $[\eta]_r$.
\end{lemma}

\begin{proof}
By \cite[Lemma 5.5(3)]{AS2} the chart morphism is finite flat and
log flat and the evaluation square is cartesian. On underlying rings
the same base change holds, since evaluation is strict. For the
ordinary tubes form the completed tensor products with $\OK$ over
$R$ along evaluation, as in \cite[Lemma 2.9]{AS2}. Finite base
change commutes with this completion. The evaluation ideal downstairs
is generated by $U_i-u_i,T-\pi$, by \'etaleness, and the ideal
upstairs is its extension. The ordinary assertion follows from
\cite[Lemmas 1.6 and 2.1 and the splitting criterion after 2.1]{AS2}.
This use of the underlying rings of the log charts works also in
the absolutely unramified case.

For the logarithmic construction one exactifies the completed
tensor products \cite[Lemmas 4.4, 5.7 and 5.8]{AS2}. Downstairs
one adjoins the unit $J_0=T/\pi$ with value $1$ on evaluation.
Upstairs the corresponding ratio $\tau^e/\pi$ is $J_0/U$.
In fact the pullback equation $U\tau^e=\pi J_0$ already supplies
this unit with its prescribed value. Conversely the upstairs unit
recovers $J_0$. Thus the ideal upstairs is extended from
$(U_i-u_i,J_0-1)$. Imposing valuation at least $t$ on the generators
gives exactly \eqref{eq:logdisc}. For rational orders one divides
the generators by $\eta$ after scalar extension, equivalently using
the inequalities on powers of the ideal in \cite[\S\S1,4]{AS2}.
The splitting assertion is \cite[Lemma 5.1 and the following criterion]{AS2}.

The geometric base of the log covering at $r$ is the vector space
$\Theta_r=\Hom_F(M_K,D_r)$. The monodromy action on the embeddings
factors through the canonical surjection
\[
 \pi_1(\Theta_r)^{\abs}\longrightarrow L^r/L^{r+}
\]
by \cite[Corollaries 5.9, 5.11 and (5.12.1)]{AS2}. Its dual on
additive coverings is the refined Swan injection
\cite[Theorem 1.24]{S09}, \cite[Theorem 2]{S12}. The covering
\eqref{eq:AS} is connected, as one sees by taking $\ell$ as a
coordinate. Its translation character kills the kernel of the
action on all embeddings. Hence it factors through the image of
$L^r$ in the Galois closure, which still kills $L^{r+}$ by normality.
Under Artin--Schreier duality the character gives $\ell$.
We take the difference in the order moving minus central throughout.
The simultaneous opposite sign amounts to negating the characters.
\end{proof}

We use Gauss valuations of restricted series. For $v(x)\ge s$,
$[x]_s$ denotes the degree-$s$ term, zero for $v(x)>s$. For an
analytic function it is a polynomial with coefficients in $D_s$.
All scales and central roots in a calculation can be taken in one
finite extension for the chosen order. A scaled equation reducing
to a linear equation with unit leading coefficient has a unique
integral analytic solution by Hensel lifting in the ring of integral
restricted series. If two central roots lay in one of the resulting
discs, the scaled difference equation at the centre would have two
integral solutions. Its unique simple reduced solution rules this
out. Thus the analytic sections through distinct roots are disjoint.
When their number equals the degree, they exhaust the finite flat
cover, as is seen on geometric fibres. Our final models are finite \'etale
over the formal polydisc. They compute the geometric reductions
in the lemma. Indeed they are normal and finite over the integral
disc algebra, hence its integral closures in their generic algebras,
and their special fibres are geometrically reduced.

\subsection{Passage to an arbitrary residue field}\label{sec:descent}

We give the approximation in a form that also allows the computation
of prescribed cyclic extensions in Section~\ref{sec:first}.

\begin{lemma}\label{lem:approx}
Given a finite subset of $F$, finitely many elements of $\OK$
and a precision $M>1$, there exists a complete discretely valued
subfield $K_*\subset K$ of index one with finitely generated
residue field $F_*/\Fp$ containing the given residues. The chosen
elements can be approximated in $\cO_{K_*}$ to valuation at least
$M$, including a uniformizer $\pi$ by a uniformizer $\pi_*$.
\end{lemma}

\begin{proof}
In equal characteristic use a coefficient field and keep finitely
many digits. In mixed characteristic choose a Cohen subring $C_0$
of $\OK$ with residue $F$ \cite[Tag 032A]{CohenRef}. Then
$\OK=C_0[\pi]$, with basis $1,\pi,\ldots,\pi^{E-1}$ over $C_0$.
Indeed these powers suffice by successive approximation modulo
$p$, and their valuation classes modulo $E$ are distinct. Write
$f(X)$ for the resulting Eisenstein polynomial of $\pi$.

Fix a $p$-basis of $F$ and lifts in $C_0$. For any large integer
$n$ we can approximate all coefficients of $f$ and of the chosen
elements in this basis of powers of $\pi$ modulo $p^n$ inside a
complete unramified sub-DVR of $C_0$ with finitely generated residue
field. To see this, express each coefficient modulo $p$ using the
monomial basis of $F$ over $F^{p^n}$. Subtract the lifted sum,
divide by $p$ and repeat $n$ times. Each expression uses finitely
many basis lifts and $p^n$th powers of auxiliary lifts. For the
latter only the residues matter modulo $p^n$, by the binomial
theorem.

Let $F_*$ be generated by all the residues used, including the
prescribed ones. The selected $p$-basis elements remain
$p$-independent over $F_*^p$. Extend them to a $p$-basis of $F_*$,
which is a separating transcendence basis over $\Fp$. Lift it to
$C_0$ retaining the selected lifts. The completion at $(p)$ of
the localized polynomial ring over $\Z_p$ in these lifts embeds
in $C_0$ by residue algebraic independence. Adjoin the finite
\'etale residue extension to $F_*$ inside $C_0$ by Hensel's lemma.
This gives the required subring.

The monic approximation $f_*$ is Eisenstein for $n$ large and
$v(f_*(\pi))\ge nE$, while $v(f_*'(\pi))=v(f'(\pi))$ is fixed
and finite. Hensel's estimate gives a root $\pi_*$ in $K$ as
close to $\pi$ as desired. Adjoining it to the fraction field of
our subring proves the assertion, including approximation of the
chosen elements by substitution.
\end{proof}

Here is how we will use the lemma. Trivialize $D_r$ by a root of
$X^m-\pi^n$ for $r=n/m$. Include in the finite subset the residues
whose differentials occur and the coefficients of polynomials
defining the finitely many geometric multipliers. In $\Fbar$ those
multipliers are algebraic over $F_*$. The analogous root for $\pi_*$
can be chosen to have the same initial term, by adjusting by a root
of unity of order prime to $p$. Also $\dl\pi_*$ maps to $\dl\pi$.
A prescribed nonzero form therefore lifts to a form over $K_*$
with nonzero image. For a pure residue form one can lift within
the residue summand.

Apply the construction over $K_*$ and take the compositum with
$K$. The nonzero pairing preserves the log break and transports
the character by \cite[Lemma 4.10(2)]{KS}. Ordinary upper bounds
are preserved by the index-one inclusion. Wild inertia maps into
wild inertia, so any restriction on the wild image given by killing
a term of the derived or Frattini series persists. The same holds
for the cyclotomic restriction in Section~\ref{sec:meta}. The value
of $E$ is unchanged.

\section{Realization with elementary abelian layers}\label{sec:towers}

We prove a realization statement with separate control of the two
radii. A bound $r$ on the log break means that $L^{r+}$ acts
trivially, and similarly for the ordinary bound.

\begin{proposition}\label{prop:towers}
Let $d\ge2$ and $0<r<dC$. The following forms occur on the last
log group of finite Galois extensions killing $\Phi^d P$, with
log break at most $r$.
\begin{enumerate}
 \item Every element of $D_{-r}\,\dl\pi$ occurs.
 \item Every element of $\Om_F\otimes_F D_{-r}$ occurs with
 ordinary break at most $b$, for any prescribed $b>1$ with $b\ge r$.
\end{enumerate}
\end{proposition}

By Section~\ref{sec:descent} we may assume $F$ finitely generated
over $\Fp$. All bounds are stable under finite composita. It
suffices to realize each geometric multiple of a basis vector.
We work with the charts of Section~\ref{sec:tubes}. We first give
three calculations shared by the two constructions.

\subsection{Powers, wild displacements and the final equation}

Given $\epsilon>0$ and $r$, every sufficiently large $p$-power
$Q$ satisfies
\begin{equation}\label{eq:powers}
 v\binom Qj+j\epsilon>r\qquad(1\le j\le Q).
\end{equation}
Only $j\le r/\epsilon$ require checking. Use
$\binom Qj=(Q/j)\binom{Q-1}{j-1}$ in mixed characteristic and
Frobenius in equal characteristic. Thus a change of a unit of
order at least $\epsilon$ leaves its $Q$th power fixed through
order $r$.

\begin{lemma}\label{lem:wild}
Suppose $H$ is a closed subgroup of $P$ fixing the inputs $u,c$
of one of the equations below, with $Q>1$ a power of $p$.
\[
\begin{array}{ccl}
 x^Q(1+x^l)=u & v(x)>0,\quad l>0,\quad p\nmid l & \delta=l v(x),\\
 x^Q-cx=u & v(x)=0 & \delta=v(c).
\end{array}
\]
If $0<\delta<C(1-1/Q)$, then $\Phi H$ fixes $x$.
\end{lemma}

\begin{proof}
Put $D=\sigma(x)/x-1$ for $\sigma\in H$. It has positive
valuation by the trivial graded action. In the two cases its
equation is, respectively,
\begin{align*}
 (1+D)^Q\bigl(1+\xi((1+D)^l-1)\bigr)-1&=0,\qquad
      \xi=x^l/(1+x^l),\\
 (1+D)^Q-1-cx^{1-Q}D&=0.
\end{align*}
The coefficient of $D$ has valuation $\delta$ since $v(Q)>\delta$,
and that of $D^Q$ is a unit. For $1<j<Q$ all coefficients are
strictly above the chord from $(1,\delta)$ to $(Q,0)$. For the
binomial terms in mixed characteristic, those with $j<Q/p$
have valuation at least $2E>\delta$, and for $j\ge Q/p$ we have
$E>\delta(Q-j)/(Q-1)$. Terms involving $\xi$ have valuation
at least $\delta$. Higher terms are integral. Thus every nonzero
$D$ has valuation $\delta/(Q-1)$. The identity
$1+D_{\sigma\tau}=(1+D_\sigma)\sigma(1+D_\tau)$ shows that the
initial term at this degree is a continuous homomorphism to an
additive group of exponent $p$. Its kernel fixes $x$.
\end{proof}

The last step starts with a uniformizer $w$ of valuation $1/e$
and a unit $z$ lifted in the current chart. Take
\begin{equation}\label{eq:last}
 y^p-y=zw^{-s},\qquad p\nmid s,\qquad 0<h=s/e<C.
\end{equation}
Every root has valuation $-h/p$, so the extension is totally
ramified of degree $p$. Translation by $Y$ changes the left side by
\begin{equation}\label{eq:translate}
 Y^p-Y+\sum_{i=1}^{p-1}\binom pi y^{p-i}Y^i .
\end{equation}
The terms in the sum have coefficient valuations at least
$E-(p-1)h/p>0$. At the centre Hensel's lemma lifts all $p$
translations over the field containing $y$. The step is therefore
cyclic also in mixed characteristic.

For its chart choose $i,j$ with $-si+pj=1$ and set
\[
 \tau=y^i w^j,\quad J=y^p w^s,\qquad
 w=\tau^p J^{-i},\quad y=\tau^{-s}J^j.
\]
The uniformizer is $\tau$ and the equation
$J-\tau^{s(p-1)}J^{j-si}=z$ solves \'etale-locally for the unit
$J$ at $\tau=0$. Indeed the dependence on $J$ on the right is
through $w$ when the other coordinates are fixed. The inverse
monomials have integral exponents, with negative powers of the
parameter used only on the generic fibre.

Assume the preceding stages split on a base disc. If on one such
branch $R=z'(w')^{-s}-zw^{-s}$ is integral, the equation
\eqref{eq:translate} with right side $R$ gives the whole remaining
degree-$p$ cover there. It is monic with derivative reducing to
$-1$ and has reduction
\begin{equation}\label{eq:read}
 Y^p-Y=\bar R.
\end{equation}
All roots have integral displacement. Conversely $y+Y$ has
valuation $-h/p$ and the inverse substitutions recover the
specified chart, since $\tau'$ has positive valuation and $J'$
has the prescribed residue. If $\bar R=0$ the cover splits by
Hensel lifting. If $\bar R$ is a nonzero linear form on the log
disc we use Lemma~\ref{lem:tube}.

\subsection{The uniformizer direction}\label{sec:uniform}

Put $k=d-1$. We distribute the order $r$ among $k$ drops
$\delta_1,\ldots,\delta_k$ and a final order $h$, all strictly
between $0$ and $C$. Such a choice is possible since $r<dC$.
Write $h_j=r-\sum_{i=1}^j\delta_i$, so $h_0=r$ and $h_k=h$.
We will approximate the drops, defining $h$ each time as the
remainder.

After a finite unramified extension with residue field $F'/F$ take
$w_0=\lambda$, $\lambda^N=\pi$, with $N$ prime to $p$, divisible by
the prime-to-$p$ part of $\den(r)$, and
\[
 d_0=1/N<\min(1,r/2,r-h).
\]
Successively choose
\begin{equation}\label{eq:wchain}
 \begin{gathered}
 e_0=N,\quad e_j=e_{j-1}q_j,\quad
 \delta_j=l_j/e_j,\qquad p\nmid l_j,\\
 w_j^{q_j}(1+w_j^{l_j})=w_{j-1},\qquad v(w_j)>0.
 \end{gathered}
\end{equation}
Take the $p$-powers $q_j$ sufficiently large that the choices
of $l_j/e_j$ approximate the initial drops while keeping all
strict inequalities. Require in addition
$\delta_j<C(1-1/q_j)$, \eqref{eq:powers} for each $q_j$ with
$\epsilon$ a fixed positive lower bound for the eventual $h$, and
$e_k r\in p\Z$. The mesh for each choice of $\delta_j$ is at most
$2/e_j$, so these requirements are compatible. Then
\[
 s=e_k h=e_k r-\sum_{j=1}^k l_j e_k/e_j\equiv-l_k\pmod p.
\]
The small branch of each equation in \eqref{eq:wchain} has degree
$q_j$ by Hensel factorization at zero and the valuation $1/e_j$
of every small root. It is separable since $v(q_j)>\delta_j$.
Each $w_j$ is a uniformizer, and the chart is obtained by
substituting for $w_{j-1}$.

To allow arbitrary multipliers adjoin also, directly over the tame
stage, the roots
\begin{equation}\label{eq:aux}
 B_i^{Q_0}-\lambda B_i=u_i\qquad(1\le i\le f)
\end{equation}
for an arbitrarily large $p$-power $Q_0$ with $d_0<C(1-1/Q_0)$.
The $\bar u_i$ remain a $p$-basis after separable residue extension.
Thus the residue degree $Q_0^f$ already reaches the degree bound,
the residue field is $(F')^{1/Q_0}$ and $\lambda$ stays a
uniformizer. The derivative has valuation $d_0$. On the chart we
eliminate $U_i$ by \eqref{eq:aux}, obtaining the new residue
parameters $B_i$. The chain \eqref{eq:wchain} stays totally
ramified over this extension. The chart of the unramified stage
is \'etale in the old residue coordinates, and remains so after
these substitutions.

Take $z$ with arbitrary nonzero residue in $(F')^{1/Q_0}$, lifted
by a regular expression in the $B_i$ and the \'etale coordinates
of the unramified stage. Apply \eqref{eq:last} with $w=w_k$,
$e=e_k$. By Lemma~\ref{lem:wild} both \eqref{eq:aux} and the
first step of \eqref{eq:wchain} are fixed by $\Phi P$. They use
only one layer since their inputs are fixed by $P$.
Inductively $\Phi^k P$ fixes the field before \eqref{eq:last}.
The cyclic last step is fixed by $\Phi^d P$, hence so is the
Galois closure by normality.

We now work on the log discs of orders $t\ge r$. The unramified
step splits by \'etaleness, with changes of order at least $r$.
For $D_j=w'_j/w_j-1$ we have
\[
 v(D_0)\ge r,\qquad [D_0]_r=N^{-1}[T'/\pi-1]_r .
\]
In \eqref{eq:aux} scale $B_i'-B_i$ to order $r-d_0$ and divide
the difference equation by a scalar of order $r$. The linear term
from $-\lambda B_i$ has unit coefficient after scaling.
The $Q_0$ term in the derivative is negligible since $v(Q_0)>d_0$.
Higher powers disappear since $2(r-d_0)>r$, and the change of
$\lambda$ has order at least $r+d_0$. Thus Hensel lifting gives
$v(B_i'-B_i)\ge r-d_0>h$ and hence $v(z'-z)>h$.

At step $j$ the exact relative equation is
\[
 (1+D_j)^{q_j}
 \left(1+\frac{w_j^{l_j}}{1+w_j^{l_j}}
                  ((1+D_j)^{l_j}-1)\right)=1+D_{j-1}.
\]
Scale $D_j$ to order $h_j$ and divide the difference by order
$h_{j-1}=\delta_j+h_j$. By \eqref{eq:powers} the $q_j$th power
contributes nothing on reduction. The reduced linear equation gives
\[
 v(D_j)\ge h_j,\qquad
 l_j[w_j^{l_j}]_{\delta_j}[D_j]_{h_j}=[D_{j-1}]_{h_{j-1}} .
\]
The discs for different central roots are disjoint at each step
by uniqueness of the lifted solution. We have accounted for
$[F':F]Q_0^f e_k$ branches before the final equation. Since $w_k^s$
has valuation $h$, its inverse contributes just the linear term
$-sD_k$ in the relative variation at the order of interest.
Consequently \eqref{eq:read} has right side
\begin{equation}\label{eq:woutput}
 \bar R=
 \frac{-s\bar z}{N\prod_{j=1}^k l_j}\,
 \frac{[T'/\pi-1]_r}{[w_k^s\prod_{j=1}^k w_j^{l_j}]_r}.
\end{equation}
This is zero for $t>r$. At $t=r$ the multiplier of the
uniformizer coordinate is nonzero.

There is freedom to choose the entire multiplier. Fix $\lambda$
and the chain \eqref{eq:wchain} in an algebraic closure first.
The denominator of \eqref{eq:woutput} is then fixed before choosing
$F'$ and $Q_0$. The union of $(F')^{1/Q_0}$ over the indicated
choices is $\Fbar$. Use the embedding giving the selected roots
and choose $\bar z$ there. Lemma~\ref{lem:tube} proves the first
assertion of Proposition~\ref{prop:towers}.

\subsection{Residue differentials with an ordinary bound}\label{sec:residue}

Here the loss in the first step is important. Put
$\kappa=\min(r,b-1)$, the lower bound for the relative order of
the moving uniformizer on both kinds of discs. Choose
\begin{equation}\label{eq:delta}
 0<\delta_j<C,\qquad h_j=r-\sum_{i=1}^j\delta_i,\qquad
 0<h=h_k<C,\qquad h_1<\kappa .
\end{equation}
Indeed we may choose $\delta_1$ strictly between
$\max(0,r-\kappa,r-kC)$ and $\min(C,r)$, omitting $r-kC$ if
$C=\infty$. Here $r-\kappa\le1<C$. Split the remainder into $k$
positive parts below $C$. By approximation take $\delta_j=n_j/N$
for a common arbitrarily large $N$ prime to $p$ and divisible by
the prime-to-$p$ part of $\den(r)$. We can keep fixed positive
slack in \eqref{eq:delta}.

Let $q$ be the $p$-part of $\den(r)$, $e=Nq$, $s=eh$. If $q>1$,
then $s=er-q\sum n_j$ is prime to $p$. If $q=1$, vary $n_k$
by one if needed to achieve this. Take the same kind of unramified
and tame preliminary steps as before. For $q=1$ put $w=\lambda$,
and otherwise take the small branch
\begin{equation}\label{eq:smallw}
 w^q(1+w)=\lambda .
\end{equation}
Choose $N$ large enough that $1/e<C(1-1/q)$ when $q>1$,
$2(\kappa-1/e)>\kappa$ and $1/e<\kappa-h$. The small branch is
separable, totally ramified of degree $q$ and has uniformizer $w$.

Independently of \eqref{eq:smallw}, start with $x_{i,0}=u_i$
and take
\begin{equation}\label{eq:xchain}
 x_{i,j}^{Q_j}-\lambda^{n_j}x_{i,j}=x_{i,j-1}
 \qquad(1\le i\le f,\ 1\le j\le k).
\end{equation}
Choose the $p$-powers $Q_j$ large enough for \eqref{eq:powers}
with $\epsilon=h$ and for $\delta_j<C(1-1/Q_j)$. At stage $j$
the residues give the successive roots of the $p$-basis, so the
residue field is $(F')^{1/(Q_1\cdots Q_j)}$. This forces full
degree $Q_j^f$ and index one at the step. The derivative has
valuation $\delta_j$. The chart eliminates the preceding residue
parameters by \eqref{eq:xchain} and leaves the final $x_{i,k}$
as parameters. After substituting for $\lambda$ by
\eqref{eq:smallw}, $w$ is the uniformizer. Again the first row
of \eqref{eq:xchain} and \eqref{eq:smallw} use the same elementary
abelian layer. Lemma~\ref{lem:wild} shows that $\Phi^k P$ fixes
the intermediate field.

Fix one $i$ and a unit $c$ lifted in this chart, and use
\eqref{eq:last} with
\[
 z=c^p x_{i,k}.
\]
Its Galois closure kills $\Phi^d P$. To verify the bounds consider
the following two families of discs.
\[
\begin{array}{lcc}
 &v(U'_i-u_i)&v(T'/\pi-1)\\ \hline
 \text{logarithmic of order }t\ge r &\ge t&\ge t\\
 \text{ordinary of order }t>b &\ge t&\ge t-1
\end{array}
\]
In both rows the residue inputs move by order at least $r$ and
$\lambda$ moves relatively by order at least $\kappa$. In
\eqref{eq:smallw} scale the relative increment of $w$ to order
$\kappa-1/e$ and divide by order $\kappa$. Only the linear term
from $1+w$ survives among the terms in the increment since
$v(q)>1/e$ and $2(\kappa-1/e)>\kappa$. Thus $v(w'/w-1)>h$.
For $q=1$ the tame estimate suffices.

Write $\Delta x=x'-x$. In \eqref{eq:xchain} scale
$\Delta x_{i,j}$ to order $h_j$ and divide the difference by
order $h_{j-1}$. The power is negligible by \eqref{eq:powers}.
The change in $\lambda^{n_j}$ contributes order at least
$\delta_j+\kappa>\delta_j+h_j$, precisely where we use the
first drop in \eqref{eq:delta}. We obtain
\[
 v(\Delta x_{i,j})\ge h_j,\qquad
 -[\lambda^{n_j}]_{\delta_j}[\Delta x_{i,j}]_{h_j}
       =[\Delta x_{i,j-1}]_{h_{j-1}}.
\]
This gives all $[F':F]e(\prod_j Q_j)^f$ branches before the last
step. Every chart coordinate moves by order at least $h$.
The binomial theorem therefore gives $v((c')^p-c^p)>h$. Taking
the $p$th power lets the residue of the multiplier vary freely
while suppressing its own contribution. We get
\begin{equation}\label{eq:xoutput}
 \bar R=(-1)^k\bar c^p
       \frac{[U'_i-u_i]_r}{[w^s\lambda^{\sum n_j}]_r}.
\end{equation}
This vanishes on every log disc of order $>r$ and every ordinary
disc of order $>b$. At log order $r$ it reads $d\bar u_i$.
Fix $N,n_j,q,\lambda,w$ first. Then enlarge $F'$ and the $Q_j$
so that the required $\bar c$ is available. Since $\Fbar$ is
perfect, \eqref{eq:xoutput} realizes every multiplier. This proves
Proposition~\ref{prop:towers}.

\section{The absolute grades and the Frattini cutoffs}\label{sec:cutoff}

\subsection{Proof of Theorem~\ref{main:iso}}

Taking $d$ sufficiently large in Proposition~\ref{prop:towers}
and adding characters gives $A_a=M_K\otimes D_{-a}$.
We now justify the shift comparison \eqref{eq:R} on all absolute
characters. It is important here that the two last groups of a
finite extension need not coincide.

Start with a finite quotient killing $L^{a+}$ through which the
given character factors. Enlarge it by a uniformizer realization
at $a$ from Section~\ref{sec:uniform}. Its refined log tensor now
has a pairing of nonzero residue. Pass to the index-one extension
$D/K$ of Section~\ref{sec:input}. Since $\Om_{F_D}=0$, the log
map keeps precisely the residue, and the tensor survives. Thus
\cite[Lemma 4.10(2)]{KS} gives compatibility for every pairing,
including the original one when its residue vanishes. Ordinary
characteristic forms commute with this restriction by
\cite[(4.19)--(4.21)]{S23}. Over $D$ the groups at $a$ and $a+1$
coincide in the two respective numberings, so \eqref{eq:R} holds
there by \cite[Proposition 4.2]{Ooe}. The map $\T_K\to\T_D$
is injective on elements and the twist by the graded line preserves
this injectivity. This proves \eqref{eq:R} over $K$.

At ordinary index $b$, the image of $R_{b-1}$ now fills the line
$D_{1-b}$ in \eqref{eq:ordseq} twisted by $D_{-b}$. For the
projection to $\Om_F\otimes D_{-b}$ take the residue construction
of Proposition~\ref{prop:towers} at $r=b$ with ordinary bound $b$.
Its character on the image of $L^b$ extends to the image of $N^b$
in this finite quotient by linear algebra, since $N^{b+}$ acts
trivially. Formula \eqref{eq:Q} gives the prescribed projection.
Adding a character from the uniformizer line supplies any desired
lift. This proves Theorem~\ref{main:iso}. In particular
\begin{equation}\label{eq:exact}
 A_a\xrightarrow{R_a} B_{a+1}
     \xrightarrow{Q_{a+1}} A_{a+1}
     \xrightarrow{R_{a+1}} B_{a+2}\longrightarrow\cdots
\end{equation}
is exact at all terms with both neighbours. The maps describe
the compact grades as well, by continuous duality.

\subsection{An upper bound retaining the wild order}

\begin{proposition}\label{prop:upper}
Suppose $E<\infty$ and a finite Galois quotient has wild image
$W$ with $\Phi^d W=1$, $d\ge1$. Its largest positive log break
$a$, taken as zero in the tame case, satisfies
\[
 a\le\left(d-\frac{d-1}{|W|}\right)C .
\]
\end{proposition}

\begin{proof}
First take perfect residue field and use classical upper numbering.
Passing to the maximal tame subextension reduces to a totally
ramified $p$-extension, since both $a$ and $C$ scale by the tame
index. For $d=1$ use the cyclic quotients of order $p$. In one
of these with break $t$ the different exponent is $(p-1)(t+1)$.
It is also the valuation of the derivative of an Eisenstein
polynomial at its uniformizer \cite[Chaps.~III--IV]{Serre}.
The nonzero derivative terms have distinct valuation classes
modulo $p$, and the leading term has valuation $pE+p-1$ in the
extension's normalization. Thus $t\le C$.

For $d\ge2$ set $H=\Phi^{d-1}W$, $m=|W/H|$, and let $u$ be the
last break of $W/H$ or zero if trivial. Inductively $u\le(d-1)C$.
If $a>u$, Herbrand transitivity gives the last break for $H$
over the intermediate field as
\[
 \psi_{W/H}(a)=\psi_{W/H}(u)+m(a-u)\ge u+m(a-u).
\]
The group $H$ is elementary abelian, so this is at most $mC$ by
the first case. Consequently $a\le C+(1-1/m)u$, which implies
the result since $m\le|W|$. If $a\le u$ the assertion is immediate.

For arbitrary $F$ suppose $a>0$. First extend tamely by
$\pi^{1/n}$ for arbitrarily large $n$ prime to $p$. The log break
becomes $na$, so the ordinary break is at least $na$. Next use
the tangentially dominant perfect-residue extension of
Section~\ref{sec:input} over this tame field. All ordinary groups
of index $>1$ in the finite extension are preserved. The new wild
image is a subgroup of $W$ and the new constant is $nC$. Over
this field the ordinary break is the classical break plus one.
For large $n$ we obtain
\[
 na\le 1+\left(d-\frac{d-1}{|W|}\right)nC .
\]
Let $n$ tend to infinity with the original finite quotient fixed.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main:phi}]
For $d\ge2$ Proposition~\ref{prop:upper} excludes $a\ge dC$
in every finite quotient killing $\Phi^d P$. The strict loss
depends on the quotient but positivity of that loss suffices
at the endpoint. Every continuous character at a grade is detected
in a finite quotient. Proposition~\ref{prop:towers} gives the
full log space for $a<dC$.

For $b<dC$ the ordinary realization above used only towers killing
$\Phi^d P$. For $b\ge dC$ the projection $Q_b$ vanishes on $B_b(d)$,
and $R_{b-1}$ still fills $D_{1-b}$ if $b-1<dC$. When
$b-1\ge dC$, use $N^b\subset L^{b-1}$. In equal characteristic
only the realization part is needed.
\end{proof}

\section{One quotient with metabelian wild inertia}\label{sec:meta}

In mixed characteristic write $\chi_{\rm cyc}$ for the action on
all $p$-power roots of unity. Put
\[
 H=\begin{cases}
 \Phi(P)\cap\ker\chi_{\rm cyc}& E<\infty,\\
 \Phi(P)& E=\infty .
 \end{cases}
\]
Since $P'\subset H$, it suffices for the positive assertion of
Theorem~\ref{main:meta} to kill $\overline{[H,H]}$.
We prove both assertions of Proposition~\ref{prop:towers} with
this kernel and with no upper bound on $r$. For $r<2C$ we already
have the result since $\overline{[H,H]}\subset\Phi^2 P$.
We may therefore assume mixed characteristic and $r\ge2C$.
Use the finite generation reduction as before.

\subsection{The high-degree last step}

Set $\alpha=E/(p-1)$ and $n=\lceil(r-\alpha)/E\rceil-1\ge1$.
This choice gives
\[
 M=p^n,\qquad R=nE+\alpha,\qquad 0<\Delta=r-R\le E .
\]
Choose $\delta$ in the open interval $(\max(1,\Delta),C)$,
with denominators to be specified. Put
\[
 u=\delta-\Delta,\qquad h=r-\delta .
\]
Then $0<u<C$, $u+h=R$ and $0<h<r-1$.
Over an intermediate field fixed by $\Phi(P)$, with uniformizer
$w$ of valuation $1/e$, let $z$ be a unit. We arrange that
$s=eu$ is an integer prime to $p$, and take
\begin{equation}\label{eq:Kum}
 (1+X)^M=1+zw^s.
\end{equation}
The valuation of every root is $u/M$. In fact
\begin{equation}\label{eq:Kchord}
 v\binom Mj+j u/M>u\qquad(1\le j<M),
\end{equation}
since the binomial coefficient has valuation at least $2E$ when
$j<M/p$ and at least $E$ when $j\ge M/p$. The Newton polygon has
one side, and $p\nmid s$ forces degree $M$ and total ramification.
On $H$ the map $\sigma\mapsto\sigma(1+X)/(1+X)\in\mu_M$ is a
homomorphism, because $H$ fixes both the input and the roots of
unity. Thus $\overline{[H,H]}$ fixes the root and all conjugates.

\paragraph{An integral chart.}
There is a point to check before using \eqref{eq:Kchord} on the
tube. A coefficient of high valuation at the centre need not be
divisible by a power of the moving parameter in the ambient ring.
We use the freedom to lift the coefficients.
Write $T=Vw^e$ for the divisor coordinate on the intermediate
chart and lift $p/\pi^E$ to a unit $U$ in the base chart.
For $1\le j<M$ write $\binom Mj=p^{a_j}b_j$ with $b_j$ a
$p$-unit. Use $b_j(UT^E)^{a_j}$ as the coefficient of $X^j$
in the chart. On evaluation this gives exactly \eqref{eq:Kum}.
Choose $i,j'$ with $si+Mj'=1$ and set
\[
 \tau=X^i w^{j'},\quad J=X^M w^{-s},\qquad
 X=\tau^s J^{j'},\quad w=\tau^M J^{-i}.
\]
Subtract the constant term in \eqref{eq:Kum} and divide by $w^s$.
The leading term becomes $J$. Each other term on the left is a
unit times $\tau^{MeEa_j+sj-Ms}$, with strictly positive exponent
by \eqref{eq:Kchord}. The right side $z$ depends on $J$ only
through $w$ at fixed residue parameters. Hence the equation is
\'etale in $J$ at $\tau=0$, and $\tau$ is the final uniformizer.

\paragraph{The components.}
Suppose the preceding stages split on the disc and on each branch
\[
 v(w'/w-1)\ge h,\qquad v(z'-z)\ge h .
\]
The relative change of $UT^E$ is of order $>h$ on the log discs
of order at least $r$ and the ordinary discs of order $>r$,
since $U$ is a base-chart unit and $r-1>h$.
Let $\rho=\zeta_p-1$ for a primitive $p$th root of unity and set
\[
 1+X'=(1+X)(1+\rho Y).
\]
On the unit disc in $Y$ we have $v(X')=u/M<\alpha=v(\rho)$.
The changes of the lifted coefficients, after multiplication
by $(X')^j$, have order strictly above $u+h=R$ by
\eqref{eq:Kchord}. We may therefore compute the reduction with
constant binomial coefficients. Subtract the central equation
and divide by $(1+X)^M M\rho$. The result is integral and reduces to
\begin{equation}\label{eq:Kout}
 Y-Y^p=\frac{[z'(w')^s-zw^s]_R}{[M\rho]_R}.
\end{equation}
Indeed the coefficient of $Y^j$ in
$((1+\rho Y)^M-1)/(M\rho)$ has valuation $(j-1)\alpha-v(j)$,
using that $\binom{M-1}{j-1}$ is a unit. Only $j=1,p$ have
valuation zero, and $\rho^{p-1}/p\equiv-1$ and
$\binom{M-1}{p-1}\equiv1$ in the residue field.

There are $M/p$ disjoint such discs indexed by $\mu_M/\mu_p$
acting on the central root $1+X$. In fact $v(\zeta-1)<\alpha$
for roots of $p$-power order greater than $p$. On each disc the
reduction is monic up to sign of degree $p$ with unit derivative.
Weierstrass preparation in $Y$ gives a finite \'etale model of
rank $p$ over the integral disc algebra. Concretely, after normalizing the coefficient of $Y^p$,
lift the reduced monic polynomial and factor out a unit by
successive approximation. At each order divide the error by the
monic polynomial on the special fibre. The remainder of degree
$<p$ corrects the polynomial and the quotient corrects the unit. The inverse monomials recover the chart
since $v(X'-X)\ge\alpha>u/M$. On each geometric fibre the disjoint
discs account for rank $M$, the degree of the finite flat map.
Thus \eqref{eq:Kout} describes the entire final cover.

\subsection{The two inputs}

The construction needs one elementary abelian layer before
\eqref{eq:Kum}. We specify it for each summand. In the choices
below let $\delta$ range in a fixed closed subinterval of
$(\max(1,\Delta),C)$ with nonempty interior, so that all inequalities
have fixed slack.

\paragraph{Uniformizer.}
Use the first step of \eqref{eq:wchain} and the independent
residue extension \eqref{eq:aux}. Choose a large $N$ prime to
$p$ divisible by the prime-to-$p$ part of $\den(\Delta)$ and then
a large $p$-power $q$ with $e=Nq$, $e\Delta\in p\Z$. Take
\[
 \lambda^N=\pi,\qquad w^q(1+w^l)=\lambda,\qquad
 p\nmid l,\qquad \delta=l/e .
\]
Then $s=l-e\Delta$ is prime to $p$. Require \eqref{eq:powers}
for $q$ with $\epsilon=r-C$ and $\delta<C(1-1/q)$.
The unit $z$ supplied by \eqref{eq:aux} has
$v(z'-z)\ge r-1/N>h$. The calculation of Section~\ref{sec:uniform}
gives $v(w'/w-1)\ge h$ on the log discs of orders at least $r$,
and
\[
 [z'(w')^s-zw^s]_R
   =\frac{s\bar z}{Nl}\,[w^{s-l}]_{-\Delta}[T'/\pi-1]_r .
\]
This vanishes above $r$ and gives all multiples of $\dl\pi$ at
$r$ by varying $\bar z$.

\paragraph{Residue differentials.}
Use one row of \eqref{eq:xchain}. Take $N$ as above, but now let
$q$ be exactly the $p$-part of $\den(\Delta)$. Choose
$\delta=m/N$, $e=Nq$ and $s=qm-e\Delta$. If $q>1$ then $p\nmid s$.
Otherwise adjust $m$ by one if necessary. With $\lambda^N=\pi$
take $w$ from \eqref{eq:smallw}, or $w=\lambda$ when $q=1$.
Independently take
\[
 x_i^Q-\lambda^m x_i=u_i,\qquad z=c^p x_i
\]
with $Q$ sufficiently large as in Section~\ref{sec:residue}.
On log discs of orders at least $r$ and ordinary discs of orders
$>r$, the relative change of $w$ has order at least $r-1-1/e>h$
for large $N$. The change of $x_i$ has order at least $h$, and
\[
 [z'(w')^s-zw^s]_R
   =-\bar c^p [w^s\lambda^{-m}]_{-\Delta}[U'_i-u_i]_r .
\]
This vanishes on the strict discs and gives all multiples of
$d\bar u_i$ on the log disc at $r$. In both cases the intermediate
field is fixed by $\Phi(P)$ by Lemma~\ref{lem:wild}. This proves
the stronger realization statement with kernel $\overline{[H,H]}$.

\subsection{Optimality}

\begin{proof}[Proof of Theorem~\ref{main:meta}]
The realization just proved gives the two isomorphisms on grades
by the projection and shift argument of Section~\ref{sec:cutoff}.
For the obstruction suppose a nonzero character of a log grade
survives in $G_K/P'$. Inflate it to the image of $L^a$ in $P/P'$.
It extends to a continuous character of $P/P'$ with values in
$\Q_p/\Z_p$. Indeed take a finite abelian quotient detecting it
and use divisibility of the target. The resulting character of $P$
extends to $PU$ for some open normal $U\subset G_K$ by taking
$P\cap U$ in its kernel and using $PU/U=P/(P\cap U)$.
The fixed field of $PU$ is finite tame of some index $m$.
Its rank-one character has log break $ma$ by tame scaling.
The integrality theorem \cite[Theorem 1.3]{KS} forces $ma$ to
be an integer, impossible if $p\mid\den(a)$. Theorem~\ref{main:iso}
gives a nonzero absolute grade there.
\end{proof}

For these denominators the two assertions say respectively
\[
 P''\cap L^a\subset L^{a+},\qquad
 L^a=(P'\cap L^a)L^{a+},
\]
which gives the assertion about $P'/P''$ in the introduction.
For imperfect $F$ there is also an obstruction at every other
positive log grade. In a tame scale the coefficients supplied by
the last rank-one character belong to $F^{\sep}$ by
\cite[Proposition 3.5]{Ooe} and tame log functoriality. This misses
geometric coefficients, and the same holds for the ordinary
projection by \eqref{eq:Q}.

\subsection{Comparison with the finite residue field case}

For finite $F$ one can obtain the positive assertion of
Theorem~\ref{main:meta} by classical local class field theory.
We give the argument to isolate the role of the geometric
coefficients. Choose a tame index $N$ such that $r=Na>1$ has
$p$-power denominator, and take a tame field $T$ with
$\lambda^N=\pi$ and residue field $\mathbf F_q$ as large as
desired. By local reciprocity there is a totally ramified elementary
abelian extension $V/T$ of degree $q$ with sole break $1$.
Use the quotient $U_T^1/U_T^2$ of the principal units, killing
a uniformizer and the prime-to-$p$ roots of unity. For $q$ large
enough $u=1+q(r-1)$ is an integer. Herbrand's theorem gives
\[
 L_K^a=L_T^r=L_V^u,\qquad L_K^{a+}=L_T^{r+}=L_V^{u+}.
\]
Local reciprocity over $V$ identifies the grade of its abelian
quotient with $U_V^u/U_V^{u+1}$, of order $q$. The $q$ characters
thus obtained on the absolute grade kill $P''$, since
$P'\subset G_V$ and $P''\subset G_V'$. Their forms at $r$ over
$T$ are fixed by $G_V$. In the scale $\lambda^{-r}$ this means
their coefficients lie in $\mathbf F_q$, since the scale is fixed
by $G_T$ and $V/T$ is totally ramified. Injectivity fills all $q$
coefficients. Enlarging $q$ through unramified extensions and
using tame transport gives the full geometric line at $a$.
The ordinary assertion follows by the classical shift.

\section{Simultaneous last groups}\label{sec:joint}

Fix $a>0$, $b>1$ with $a\le b\le a+1$. Define
\[
 \Gamma=G_K/(L^{a+}N^{b+}),\qquad J=\im_\Gamma(L^aN^b).
\]
Both factors of $J$ are killed by $p$ and commute, since $P$
centralizes each grade. The dual of $J$ embeds by restriction in
$A_a\oplus B_b$.

\begin{theorem}\label{thm:joint}
In the coordinates of Theorem~\ref{main:iso}, the image is
\begin{equation}\label{eq:joint}
\begin{array}{c|l}
 b=a & \{(Q_a\beta,\beta):\beta\in B_a\}\\[2pt]
 a<b<a+1 & (\Om_F\otimes_F D_{-a})\oplus D_{1-b}\\[2pt]
 b=a+1 & \{(\xi,R_a\xi):\xi\in A_a\}.
\end{array}
\end{equation}
The same formula holds upon further quotienting $\Gamma$ by
the image of $P''$, or by that of $\Phi^d P$ when $d\ge2$ and $a<dC$.
\end{theorem}

\begin{proof}
At either endpoint one group is contained in the other and the
right limits have the same inclusion. The relevant full grade
is preserved in each of the stated quotients. This gives the
two graphs. In the open strip $N^{a+1}$ and $L^b$ die in $\Gamma$.
Thus \eqref{eq:R} and \eqref{eq:Q} give the upper inclusion.
For the first summand choose $\max(1,a)<b'<b$ and realize the
residue form at $a$ with ordinary bound $b'$. This kills $N^b$.
For the second use the uniformizer construction at $b-1<a$.
It kills $L^a$, has ordinary bound $b$ by \eqref{eq:interlace},
and realizes the whole second line by $R_{b-1}$. The two
constructions of Sections~\ref{sec:towers} and \ref{sec:meta}
allow the indicated restrictions on wild inertia.
\end{proof}

In the open strip the image of $L^a\cap N^b$ in the product of
the two absolute grades is
\[
  (\Om_F\otimes D_{-a})^\perp\times (D_{1-b})^\perp .
\]
Indeed a pair annihilates the image precisely when the first
character and the negative of the second agree on the intersection.
They then glue to a character of $L^aN^b$, since each is invariant
under $P$. This character kills $L^{a+}N^{b+}$. Apply the middle
row of \eqref{eq:joint}, which is unchanged by the sign, and use
compactness of the image.

\begin{corollary}\label{cor:real}
The finite-dimensional $G_K$-stable $\Fp$-subspaces of
\eqref{eq:joint} are exactly the duals of the products of the last
groups in finite Galois quotients with the two given upper bounds.
The separate duals are their projections. Every pair of characters
in \eqref{eq:joint} occurs as a weight on $J$ of an irreducible finite-image
complex representation of $\Gamma$. The same restrictions on wild inertia as in
Theorem~\ref{thm:joint} are available.
\end{corollary}

\begin{proof}
For a subspace $V$, divide $\Gamma$ by $V^\perp\subset J$, a
closed normal subgroup. Its finite subgroup $J/V^\perp$ survives
injectively in a finite quotient by profiniteness. The converse
and the projection statement follow by duality.

For a single character take $V$ spanned by its orbit, which is
finite by continuity and compactness. In the resulting finite
quotient exponentiate the character via a primitive $p$th root of
unity in $\mathbf C$, and induce from the image of $J$. Any
irreducible constituent contains the prescribed weight by Frobenius
reciprocity. All its weights on this normal abelian subgroup
form one orbit with constant multiplicity.
\end{proof}

Both upper bounds are attained precisely when both components
of the weight are nonzero. For imperfect $F$ such a pair exists
in every row. For perfect $F$ it exists only when $b=a+1$.

\section{Tame change of the ordinary groups}\label{sec:change}

The usual log scaling rule has a counterpart involving both
filtrations for the ordinary groups. For instance, in the
geometric setting Hu \cite{Hu} uses multiplicativity of the Swan
conductor under tame pullback together with estimates for total
dimension. Our formula determines each ordinary group under the
pullback. We first prove a decomposition
valid even for inseparable residue extensions.

\begin{lemma}\label{lem:indexone}
For any extension $D/K$ of complete discretely valued fields of
ramification index one, choose a compatible map of absolute groups.
For every rational $t>1$,
\[
 N_K^t=L_K^t\,\im N_D^t .
\]
\end{lemma}

\begin{proof}
The right side is a closed subgroup of the left by normality of
$L_K^t$, compactness and functoriality. A character on the ordinary
grade at $t$ killing $L_K^t$ has form on the uniformizer line by
\eqref{eq:Q}. This line maps injectively under index-one extension
since a uniformizer remains a uniformizer. If the character also
kills $N_D^t$, its form maps to zero by \cite[(4.19)--(4.21)]{S23}.
Thus it is zero. This proves generation on the grade. Apply the
same argument at every break $s\ge t$ in a finite quotient, in
decreasing order. Both generating groups at $s$ lie in the right
side at $t$, so the latter maps onto the full image of $N_K^t$.
Now pass to the inverse limit.
\end{proof}

\begin{theorem}\label{thm:tame}
For a finite tame extension $T/K$ of index $e$ and $t>1$,
\[
 N_T^t=L_K^{t/e}\,N_K^{1+(t-1)/e}.
\]
The identity also holds with right limits at all three indices.
In particular $N_T^t$ is normal in $G_K$ even for nonnormal $T/K$.
\end{theorem}

\begin{proof}
Take an index-one extension $D/K$ with perfect residue field.
The compositum $DT$ has index one over $T$ and is tame of index
$e$ over $D$. Indeed the unramified part remains unramified in
each factor, and the Eisenstein polynomial of a uniformizer over
that part remains Eisenstein. Apply Lemma~\ref{lem:indexone} to
$DT/T$. The log factor becomes $L_K^{t/e}$. Over the two perfect
residue fields we have $N_{DT}^t=N_D^{1+(t-1)/e}$ inside $G_D$
by the classical shift and tame scaling. Applying the lemma to
$D/K$ finishes the proof since $1+(t-1)/e\ge t/e$.
Taking closed right limits commutes with the nested products.
\end{proof}

More generally if $T/K$ has index $e$ prime to $p$, then
$L_K^{t/e}\,\im N_T^t=L_K^{t/e}N_K^{1+(t-1)/e}$.
A finite unramified extension of $T$ contains an $e$th root of
$\pi$, by extracting the root of a unit. Apply the lemma over
$K(\pi^{1/e})$ and then the theorem. For separable residue
extension $\im N_T^t$ alone gives the right side by
\cite[Lemma 2.2]{AS2} applied over the same intermediate field.

The formula also recovers the log groups from the ordinary groups.
For $T_e=K(\pi^{1/e})$ we have
\[
 L_K^a=\bigcap_{\substack{e>1/a\\ p\nmid e}} N_{T_e}^{ea}.
\]
In each finite quotient the other factor $N_K^{1+a-1/e}$ stabilizes
as $e$ grows at the image of $N_K^{1+a}$, contained in $L_K^a$.
The groups in the intersection are nested.

\subsection{Breaks and forms}

For any wild finite-image representation with largest log and
ordinary breaks $(a,b)$ the new pair under finite tame extension is
\[
 (ea,\ \max\{ea,1+e(b-1)\}).
\]
Indeed a product acts trivially precisely when both factors do.
More precisely, invariants under $N_T^t$ are the intersection of
the two invariant spaces given by Theorem~\ref{thm:tame}.
For complex coefficients the averaging idempotents for both
families commute by normality, so the rule transports the entire
simultaneous break decomposition on the wild part, with multiplicities.

For $e>1$ put $a=t/e$ and $b=1+(t-1)/e$. Then $a<b<a+1$ and
the theorem and its right limit identify $N_T^t/N_T^{t+}$ with
$J$ in Section~\ref{sec:joint}. Let $\lambda$ be a uniformizer
of $T$, and identify $D_x(K)=D_{ex}(T)$. Write an ordinary
character over $T$ in terms of its restrictions to the two factors as
\[
 \xi\in\Om_F\otimes D_{-a}(K),\qquad
 \beta=\gamma[\pi]_1^{-1}\wi\pi,\qquad \gamma\in D_{1-b}(K).
\]
Its ordinary form over $T$ is
\begin{equation}\label{eq:tameform}
 s(\xi)+e\gamma[\lambda]_1^{-1}\wi\lambda ,
\end{equation}
where the initial terms of the two uniformizers use their own
normalizations. Indeed $\T_K\to\T_T$ kills $D_1(K)$ in
\eqref{eq:ordseq} since $e>1$. It thus induces a splitting $s$
of the residue projection over $T$ by separability of the residue
extension. Restriction to $L_T^t$ gives the first projection
by \eqref{eq:Q} and tame log functoriality. For the other coordinate
restrict to $DT$ as in the theorem. The map $\T_T\to\T_{DT}$
kills the image of $s$ since $\T_K\to\T_D\to\T_{DT}$ factors
through a perfect-residue line followed by a change of index $e>1$.
It preserves the normalized uniformizer vector. On $D$ the ordinary
form of the restriction of $\beta$ is the shift of a log form with
residue $\gamma$. Over $DT$ the latter becomes $e\gamma$ by log
scaling. The two projections determine \eqref{eq:tameform}.

\section{The first Frattini quotient}\label{sec:first}

We now determine the two images for $G_K/\Phi P$. Its wild
characters are precisely the continuous homomorphisms $P\to\Fp$.
They admit a description by cyclic extensions over tame fields.
The main issue is to return their ordinary conductors to the
original base. When a pole order is divisible by a large power
of $p$, successive extraction of roots after passage to a perfect
residue field affects the ordinary form.

\subsection{The two tables}

Put $k=F^{\sep}$ and identify $\Om_k=k\otimes_F\Om_F$. Fix
compatible prime-to-$p$ roots of $\pi$. For $x\in\Z_{(p)}$ we
write $\pi^x$ also for the corresponding element of $D_x$.
For $z\in k$ take a lift $Z$ in a finite unramified extension
and regard $\wi Z$ as an element of $\T_K$ via unramified base
change. Changing the lift adds a $k$-multiple of $\wi\pi$.
In mixed characteristic continue to write $\rho=\zeta_p-1$
and abbreviate its initial term by $[\rho]$.

\begin{theorem}\label{thm:tables}
The logarithmic images are
\begin{equation}\label{eq:logtable}
 A_a(1)=
 \begin{cases}
 \pi^{-a}\{dz-az\,\dl\pi:z\in k\}
    & 0<a<C,\ a\in\Z_{(p)},\\
 [\rho]^{-p}\{\dl z+i\,\dl\pi:z\in k^\times,\ i\in\Fp\}
    & a=C<\infty,\\
 0 & \text{otherwise}.
 \end{cases}
\end{equation}
For the ordinary image put $c=b-1$. At $b=C+1$ in mixed
characteristic it is $\Fp[\rho]^{-p}\pi^{-1}\wi\pi$.
Otherwise it vanishes unless $c<C$ and $v_p(c)=0$.
For these remaining $c$ put $J=\max\{j\ge0:p^j c<b\}$. Then
\begin{equation}\label{eq:ordtable}
 B_b(1)=\pi^{-b}k^{1/p^J}\wi\pi+V_b .
\end{equation}
The representatives $V_b$ modulo the first summand are as follows.
\begin{enumerate}
\item If $b<C$, $j=v_p(b)\ge1$ and $b/p^j\le b-1$, take
\begin{equation}\label{eq:ties}
 V_b=\pi^{-b}\{\wi Z+\ind_{b/p^j=b-1}\,z^{1/p^j}\wi\pi:z\in k\}.
\end{equation}
\item At $b=C<\infty$ take
$V_C=[\rho]^{-p}\{\wi Z/z:z\in k^\times\}$.
\item In all other cases take $V_b=0$.
\end{enumerate}
\end{theorem}

Rational scalars in $\Z_{(p)}$ acting on forms are reduced modulo
$p$. The scale $\pi^C/[\rho]^p$ at a finite endpoint belongs
to $k^\times$, since adjoining $\mu_p$ is tame.
In \eqref{eq:ties} equality occurs at $b=p^j/(p^j-1)$.
The strict inequality defining $J$ leaves exactly the last
root at such a tie attached to its differential.

For imperfect $F$ the log projection misses geometric coefficients
at every positive level, as does the residue projection of the
ordinary image. For perfect $F$ the entire log grade survives
exactly when $a<C$ and $v_p(a)=0$. Indeed the endpoint image is
only one-dimensional over $\Fp$. The criterion for the ordinary
grade is then the shifted one at $a=b-1$.

\subsection{A cyclic calculation}

We first normalize the valuation over a field $T$ with uniformizer
$\lambda$, and use $C_T=pv_T(p)/(p-1)$. Write $z$ for the residue
of a unit $Z$ of $T$.

\begin{lemma}\label{lem:cyclic}
Suppose $0<t<C_T$ is an integer and either $p\nmid t$ or $z$ is
not a $p$th power in the residue field. Consider
\begin{equation}\label{eq:cyclic}
 y^p+\sum_{i=1}^{p-1}c_i y^i=Z\lambda^{-t},\qquad
 \bar c_1=-1,\qquad v_T(c_i)>(i-1)t/p\quad(2\le i<p).
\end{equation}
The extension is cyclic of degree $p$ with log break $t$.
With character given by the residue of $\sigma(y)-y$, the form is
\begin{equation}\label{eq:cycform}
 \lambda^{-t}(dz-tz\,\dl\lambda).
\end{equation}
If $T$ has mixed characteristic and contains $\mu_p$, the Kummer
characters of a unit $Z$ with non-$p$th-power residue and of
$\lambda$ have break $C_T$ and forms $[\rho]^{-p}\dl z$ and
$[\rho]^{-p}\dl\lambda$, respectively. Here the character gives
the exponent of $\zeta_p$ on a chosen root.
\end{lemma}

\begin{proof}
Every root of \eqref{eq:cyclic} has valuation $-t/p$. Its
denominator forces degree $p$ when $p\nmid t$, and otherwise
the residue of $y\lambda^{t/p}$ does. At a central root write
$y'=y+Y$. The translated left side minus its central value
reduces to $Y^p-Y$. For the $p$th power the estimate is
$v_T(p)-(p-1)t/p>0$. For $i\ge2$ use the strict bound on
$v_T(c_i)$ for every term of positive degree in $Y$. Thus all
$p$ translations lift over the field of the root, and their
residues identify the group with $\Fp$.

For a finitely generated residue field use Lemma~\ref{lem:tube}.
If $p\nmid t$, use the chart of \eqref{eq:last} with
$J=y^p\lambda^t$. Every $c_i y^i\lambda^t$ contains a positive
power of the new parameter. If $p\mid t$, use
$x=y\lambda^{t/p}$ and solve
\[
 x^p+\sum_{i=1}^{p-1} c_i \lambda^{(p-i)t/p} x^i=Z
\]
for the residue coordinate $Z$, which we may include in a
lifted $p$-basis. The derivative in the eliminated variable
is a unit. On log discs of order at least $t$ the coefficient
changes have valuation at least $t$, so even after multiplication
by $(y+Y)^i$ they vanish on reduction. The right side of the
translated equation reduces to the variation of $Z\lambda^{-t}$.
More explicitly, at order $t$ this is
\[
 [\lambda^{-t}]_{-t}
 \bigl([Z'-Z]_t-tz[\lambda'/\lambda-1]_t\bigr).
\]
This is the evaluation of \eqref{eq:cycform}, including the minus
sign from differentiating $\lambda^{-t}$. Above $t$ it vanishes.
The translation
coordinate on the special fibre gives the specified character.

For the endpoint equations $x^p=Z$ and $x^p=\lambda$ use $Z$
as a residue coordinate and $x$ as a uniformizer, respectively.
Set $x'=x(1+\rho Y)$. Dividing the relative variation by $\rho^p$
gives $Y^p-Y$ on the left after reduction, and the indicated
log form on the right at $C_T$. It gives zero above $C_T$.
Translation by a $p$th root of unity has the stated residue
label. All these formulas use the same difference convention
as Lemma~\ref{lem:tube}.

For arbitrary residue fields apply Lemma~\ref{lem:approx} over
$T$ to the uniformizer and all coefficients, with arbitrarily
high precision. In the endpoint case one can include $\zeta_p$
by approximating it closely enough and applying Hensel to its
separable polynomial in the complete subfield. The approximating
polynomial has its roots matched equivariantly with the original
roots by Hensel lifting in the splitting field, in disjoint discs
as small as desired. The matched roots have the same translation
labels. A residue whose differential is nonzero remains
$p$-independent in the source. The indicated pairing therefore
has nonzero image, and the base change in Section~\ref{sec:descent}
proves the assertion.
\end{proof}

\subsection{A normal form for characters of wild inertia}\label{sec:normal}

Every continuous $\Fp$-character of $P$ extends to $PU$ for an
open normal $U$ as in Section~\ref{sec:meta}. Enlarge the corresponding
tame field to $T=K_0(\lambda)$ with $K_0/K$ finite unramified,
$\lambda^N=\pi$ and $p\nmid N$. In mixed characteristic include
$\mu_p$ in $T$. Such fields are cofinal among tame extensions,
by extraction of roots of units after unramified extension.

Choose an $\Fp$-linear complement $S$ to $k^p$ in $k$.
We claim that every character of $P$ is a sum of characters
at distinct indices $a=t/N$, $0<a<C$, of the form
\begin{equation}\label{eq:atom}
 y^p-y=Z\lambda^{-t},\qquad
 \begin{cases}
 z\in k^\times & p\nmid t,\\
 z\in S\setminus\{0\} & p\mid t ,
 \end{cases}
\end{equation}
and possibly, in mixed characteristic, one Kummer character of
$\pi^i Z$ at $C$, with $0\le i<p$ and $z$ taken modulo
$k^{\times p}$. Here the lifts are from the unramified part,
which may be enlarged. The characters of \eqref{eq:atom} are
cyclic characters over $T$ by Lemma~\ref{lem:cyclic}.
The indices and forms over $K$ in the log numbering are recovered
by dividing the log indices over $T$ by $N$ and using
$\dl\pi=N\dl\lambda$.

In equal characteristic use Artin--Schreier reduction. For a
pole of order $t$ divisible by $p$, eliminate a $p$th-power
part of its leading coefficient by subtracting $x^p-x$ with
pole order $t/p$ for $x$. Integral right sides give unramified
characters. In mixed characteristic first use Kummer theory to
remove the valuation and the residue modulo $p$th powers.
Here the valuation of $\pi$ over $T$ is $N$, prime to $p$.
The remaining class is a principal unit. Suppose its first
nonconstant term has order $l>0$ in $T$. If $l<NC$ and $p\mid l$,
a $p$th-power leading residue can be removed by division by
$(1+B\lambda^{l/p})^p$ for a suitable lift $B$. The other
binomial terms have higher order. If $l\ge NC$, substitution
of $1+\rho y$ for the root and division by $\rho^p$ gives
an integral equation with separable reduction and hence trivial
wild character.

Otherwise write the unit as $1+\rho^p Z'\lambda^{-t}$ with
$t=NC-l$. Here $NC$ is a multiple of $p$ since $\mu_p\subset T$.
The change of leading coefficient uses the residue of
$\rho^p/\lambda^{NC}=(\rho/\lambda^{NC/p})^p$. Thus when
$p\mid t$ the residue $z'$ is still outside $k^p$ after the
elimination just described. Indeed a $p$th root in the separable
closure of the residue field already belongs to that residue field.
The same substitution gives \eqref{eq:cyclic} with
$c_i=\binom pi\rho^{i-p}$, of valuation $(i-1)NC/p$ in $T$.
The translation label agrees with the Kummer exponent, since
$v_T(\rho y)>0$. By Lemma~\ref{lem:cyclic} its top form is
\eqref{eq:cycform} with $z'$ in place of $z$. Subtract the
character of \eqref{eq:atom} with residue $z'$ if $p\nmid t$
or with its representative modulo $k^p$ otherwise. The leading
form cancels. By injectivity the log break drops strictly. This
procedure terminates since the tame index is fixed and positive
rank-one log breaks over $T$ are integral. Each enlargement of
the unramified part requires only finitely many new residues.

This proves the claim. The unique highest index in such an
expression gives the log form by Lemma~\ref{lem:cyclic}.
Conversely all these leading terms occur. Since a character on
the image of a grade in $P/\Phi P$ extends to this elementary
abelian group by continuous linearity, this proves
\eqref{eq:logtable}. For the extension assertion one first passes
to a finite vector-space quotient separating the kernel on the
given closed subgroup.

\subsection{Computing the ordinary break before tame extension}

Let $D/K$ be the tangentially dominant index-one extension with
perfect residue field of Section~\ref{sec:input}. A character
of $P$ can be tested on $D$ since the maps on all ordinary wild
groups are onto. On $DT$ the residue field is perfect, and the
log break there divided by $N$, plus one, gives the ordinary
break over $K$. The ordinary form over $K$ is recovered by
the same tame transport of the shifted log form and injectivity
on $\T_K$. In the following computations we normalize by $v(\pi)=1$.

\begin{proposition}\label{prop:atom}
For \eqref{eq:atom} write $a=p^j c$ with $j\ge0$ and $v_p(c)=0$.
If $j=0$, the ordinary break is $1+a$ and the form is
$-az\pi^{-1-a}\wi\pi$. For $j\ge1$ put $m=\max(a-1,c)$.
The ordinary break and form are
\begin{equation}\label{eq:atomordinary}
 b=1+m,\qquad
 -m\pi^{-b}\bigl(\ind_{m=a-1}\wi Z+
                 \ind_{m=c}z^{1/p^j}\wi\pi\bigr).
\end{equation}
The formula holds for every $z\notin k^p$ when $j\ge1$.
At the mixed-characteristic endpoint the valuation generator
has ordinary break $C+1$ and form $[\rho]^{-p}\pi^{-1}\wi\pi$.
A unit generator of non-$p$th-power residue has break $C$ and
form $[\rho]^{-p}\wi Z/z$.
\end{proposition}

\begin{proof}
For $j=0$ and for the endpoint valuation generator, the log residue
is nonzero, so \eqref{eq:R} gives the assertion.
Suppose $j\ge1$. Choose a unit $V$ over $DK_0$ lifting $z^{1/p^j}$,
and put
\[
 W=(Z-V^{p^j})/\pi,\qquad x=V\pi^{-c},\qquad
 S_x=x+x^p+\cdots+x^{p^{j-1}}.
\]
The element $W$ is integral since $DK_0/K_0$ has index one.
By \eqref{eq:add} and the product rule the image of $\wi Z$
over $D$ is $\bar W\wi\pi$. Since $dz\ne0$ and $\T_K\to\T_D$
is injective on elements, $\bar W\notin\Fbar$. Otherwise
$\wi Z-\bar W\wi\pi$ would be a nonzero element of its kernel.

Translate $y=S_x+Y$. The new right side is
\begin{equation}\label{eq:two}
 W\pi^{1-a}+x+\text{terms of valuation strictly above }-m.
\end{equation}
Indeed in the $p$th power of the sum the pure powers telescope
against $S_x$. The mixed terms have valuation at least
\[
 E-(p-1)a/p-a/p^2>1-a
\]
since at most $p-1$ factors have the largest pole. In equal
characteristic these terms vanish. The new coefficient of $Y$
reduces to $-1$. For $2\le i<p$ the coefficients have valuation
at least $E-(p-i)a/p>(i-1)m/p$ by $a<C$ and $m\le a$.
Thus \eqref{eq:cyclic} applies over $DT$ at $Nm$, prime to $p$
since both $N(a-1)$ and $Nc$ are. At equality in the maximum
the leading terms of \eqref{eq:two} have nonzero sum since
$\bar W\notin\Fbar$. Translation by $S_x$ leaves the residue
label unchanged. Now \eqref{eq:cycform} over the perfect residue
field gives $-Nm$ times the leading coefficient in the
$\dl\lambda$ coordinate. Divide by $N$ in transporting to $D$
and use the shift by one. This gives \eqref{eq:atomordinary}.
When $m=a-1$, $-m=1$ in characteristic $p$.

For a unit at the endpoint use $V$ lifting $z^{1/p}$ and
$W=(Z-V^p)/\pi$. Over $DT$ divide $Z$ by $V^p$. The principal
unit $1+\pi W/V^p$ has log break $N(C-1)$ there, prime to $p$.
The Kummer substitution of Section~\ref{sec:normal} and
\eqref{eq:cycform} give the form stated in the proposition,
since $-(C-1)=1$ modulo $p$.
\end{proof}

\subsection{Noncancellation}

\begin{proof}[Completion of the proof of Theorem~\ref{thm:tables}]
Consider the summands in the normal form having the largest
ordinary break $b$. If the Kummer valuation term at $C+1$
occurs, it is alone there. Otherwise the projection onto
residue differentials detects the unique possible summand of
log break $b$ with nonzero differential, including a possible
unit at $C$. Every remaining summand at $b$ has $a=p^j(b-1)<b$.
It contributes a pure scalar by Proposition~\ref{prop:atom}.
When $j\ge1$, this strict inequality implies
$a<p^j/(p^j-1)\le C$. The scalar contributions have a common
factor $-(b-1)\pi^{-b}\wi\pi$ and their coefficients add directly,
because
\[
 k^{1/p^J}=k\oplus S^{1/p}\oplus\cdots\oplus S^{1/p^J}
 \quad\text{over }\Fp.
\]
Thus the maximum ordinary break survives. The scalar part ranges
over exactly the first summand in \eqref{eq:ordtable}. For the
differential part \eqref{eq:atomordinary} gives precisely
\eqref{eq:ties} with representatives in $S$.

To allow all $z\in k$ there, changing representatives by $p$th
powers must change the result by an allowed scalar. The extra
terms from addition in \eqref{eq:add} are multiples of $\wi p$
with coefficients in $k^{1/p}$. If $E>1$, then $\wi p=0$.
If $E=1$ and $b<C$, then $p(b-1)<b$, so $J\ge1$. At a tie
$J=j-1$ and the change in the displayed root lies in
$k^{1/p^{j-1}}$. At $C$ use the product rule instead.
All the resulting terms can be added as characters of $P$.
This proves \eqref{eq:ordtable} and exhausts the possibilities.
\end{proof}

\section{Break pairs and least ranks}\label{sec:ranks}

In this section a representation is an irreducible finite-image
complex representation of $G_K$ with nontrivial elementary abelian
wild image. Its restriction to $P$ splits into weights. After choosing
a primitive $p$th root of unity in $\mathbf C$, we view these as
$\Fp$-characters. They form one orbit, so all have the same two
breaks. Conversely any nonzero $\Fp$-character of $P$ occurs this
way, by taking a finite quotient of $G_K/\Phi P$ detecting it
and inducing from the image of $P$.

\begin{theorem}\label{thm:pairs}
For imperfect $F$ the possible pairs of breaks are exactly the
following.
\begin{enumerate}
 \item If $0<a<C$ and $v_p(a)=0$, then $b=a+1$.
 \item If $0<a\le C$ and $j=v_p(a)\ge1$, all the possibilities
 in the half-open interval below occur subject to the indicated
 arithmetic condition
 \[
   \max(a,1+a/p^j)\le b<a+1,\qquad v_p(b-1)=0.
 \]
 \item In mixed characteristic one also has $(C,C+1)$.
\end{enumerate}
For perfect $F$ keep only the first and third cases.
For each allowed pair the least rank is
\[
 n_0=\lcm(\den(a),\den(b))
\]
except for $(C,C+1)$, where it is $[K(\mu_p):K]$. In every case
the least rank divides the rank of every realization in this class.
\end{theorem}

\begin{proof}
By noncancellation the log break is the largest index in the
normal form and the ordinary break is the maximum of the
individual ordinary breaks. If $v_p(a)=0$, the term at $a$
forces $b=a+1$. Otherwise \eqref{eq:atomordinary} gives the
lower bound in the second case. For the endpoint unit the same
bound is $C$ since $C-C/p^{v_p(C)}\ge1$. Each smaller log
index gives ordinary break strictly below $a+1$. Except for the
valuation generator at $C$, every individual ordinary break has
$b-1$ of $p$-valuation zero. Conversely, to increase the break
from the lower bound to a prescribed $b$ in that interval, add
\eqref{eq:atom} at the smaller log slope $b-1$. The perfect case
follows either by the classical shift or by the tables.

We prove the dimension assertion. A wild weight gives two nonzero
forms. Inertia fixes the residue coefficients and the basis vectors
of both differential spaces. Its actions on the graded lines at
the two indices are tame characters of orders $\den(a)$ and
$\den(b)$, since these denominators are prime to $p$. Thus the
inertia orbit of the pair has size $n_0$. The multiset of pairs
is stable under inertia, giving the divisibility.

For $a<C$ use $T=K(\pi^{1/n_0})$. In \eqref{eq:atom} take $Z=1$
at a slope of $p$-valuation zero and a lifted $p$-basis element
at a slope of positive $p$-valuation. Proposition~\ref{prop:atom}
applies to the latter without a choice of complement. Add the
character at $b-1$ if needed. The characters exist over $T$
itself by Lemma~\ref{lem:cyclic}. Induce the resulting character
of $G_T$ to $G_K$. The restriction to $P$ is a sum of conjugate
characters of order $p$, so its image is elementary abelian.
Every irreducible constituent has the prescribed breaks and hence
dimension at least $n_0$. The induction has dimension $n_0$ and
is irreducible.

For $a=C$ and $b<C+1$ take the same $T$. The extension
$T(\mu_p)/T$ is unramified since $p-1\mid n_0 E$. Indeed, translate
the cyclotomic polynomial by $1$, scale the variable by an element
of valuation $v_T(p)/(p-1)$, and divide by $p$. The reduction
has degree $p-1$ and simple roots. Put $f=[T(\mu_p):T]$ and
write $k_0$ for the residue field upstairs, cyclic of degree
$f\mid p-1$ over $F$. If $K_0/K$ is the unramified extension
with residue field $k_0$, Hensel lifting gives $K_0\subset T(\mu_p)$.
Since $T/K$ is totally ramified, $T(\mu_p)=TK_0$.

We need a Kummer unit class transforming under the cyclotomic
character and having nontrivial residue modulo $p$th powers.
Choose $x\in F\setminus F^p$ and $u\in k_0^p$ with $f$ distinct
nonzero conjugates $u_i$ over $F$, for instance the $p$th power
of a nonzero primitive element. The conjugates of $1+ux$ are
independent modulo $p$th powers. In fact their logarithmic
differentials are $u_i\,dx/(1+u_i x)$. Clearing denominators in
a relation over $\Fp$ gives a polynomial of degree $<f$ over
$k_0^p$ vanishing at $x$. Since $[k_0^p(x):k_0^p]=p$, the
polynomial vanishes identically. Evaluation at $-1/u_i$ forces
the $i$th coefficient of the relation to vanish.

Lift the unit to $K_0$ and apply the idempotent
$f^{-1}\sum_g \chi_{\mathrm{cyc}}(g)^{-1}g$ to its Kummer class,
where the sum is over $\mathrm{Gal}(T(\mu_p)/T)$ and the character
is taken modulo $p$. Independence ensures nonzero residue class. By Kummer
theory, untwisting $\mu_p$ yields an invariant $\Fp$-character.
It descends to $T$ by corestriction followed by division by $f$.
It has pair $(C,C)$ by the endpoint calculation. Add the term at
$b-1$ if $b>C$ and induce as before.

Finally at $(C,C+1)$ the nonzero log residue is an $\Fp^\times$-multiple
of $[\rho]^{-p}$. Its full Galois orbit has size $[K(\mu_p):K]$
since $g(\rho)/\rho$ reduces to the cyclotomic character modulo
$p$. Every rank is therefore divisible by this degree. Induce
the character of $X^p=\pi$ over $K(\mu_p)$ for equality.
\end{proof}

\subsection{The coefficient field of the ordinary form}

Fix any lifted $p$-basis and uniformizer, and use the scale
$\pi^{-b}$. For a weight form at the ordinary break $b$, let $h$
be the least integer $\ge0$ such that all its coordinates belong
to $k^{1/p^h}$. Ooe's rationality theorem
\cite[Theorem 2.3]{Ooe} bounds the coefficient field for a
character of the entire ground-field group. The next result
measures the effect of allowing a tame orbit of wild weights.

\begin{theorem}\label{thm:rank}
For a representation of rank $n$ as in this section,
\[
 p^h\le 1+\frac1{b-1}\le 1+\den(b)\le 1+n.
\]
For every imperfect $F$ and every $j\ge1$, equality throughout
occurs at
\[
 n=p^j-1,\qquad a=b=\frac{p^j}{p^j-1},\qquad h=j .
\]
\end{theorem}

\begin{proof}
In \eqref{eq:ordtable} the scalar part has $p^J(b-1)<b$,
and the extra root in \eqref{eq:ties} occurs only at equality
with $p^j(b-1)=b$. In expressing $\wi Z$ in the chosen basis,
expand $z$ in $p$-basis monomials over $k^p$ and lift the expansion.
The product rule and \eqref{eq:add} give coefficients in $k$
except for possible multiples of $\wi p$ with coefficients in
$k^{1/p}$. The discrepancy of lifts contributes a $k$-multiple
of $\wi\pi$. A contribution from $\wi p$ occurs only if $E=1$ and $b\le
C=p/(p-1)$, where $p(b-1)\le b$. At $C+1$ the coefficient lies
in $k$. This proves the first inequality. The others follow from
$b-1\ge1/\den(b)$ and the inertia orbit argument.

Choose $Z$ among the lifted basis elements. When $a<C$, the
character of $y^p-y=Z\pi^{-a}$ over $K(\pi^{1/n})$ induces
irreducibly. Formula \eqref{eq:atomordinary} gives, up to sign,
\[
 \pi^{-b}(\wi Z+z^{1/p^j}\wi\pi).
\]
Here $z\notin k^p$, so the height is exactly $j$.
The remaining case is $j=1$, $E=1$, $a=C$. Over the totally
ramified degree-$(p-1)$ extension $K(\mu_p)$ take $X^p=1+Z$
and induce. The form is $[\rho]^{-p}\wi(1+Z)/(1+z)$. In
\eqref{eq:add} the coefficient of $\wi p$ in $\wi(1+Z)-\wi Z$
is a sum of nonzero $\Fp$-multiples of $z^{i/p}$ for $1\le i<p$.
It lies outside $k$ by $p$-independence. Here $\wi p$ is a nonzero
$F$-multiple of $\wi\pi$. This gives equality also at the endpoint.
\end{proof}

\begin{example}
The unbounded heights also occur in the open strip, on pure
uniformizer forms. For $j\ge1$ put $c=1/(p^j+1)$, $a=p^j c$,
$b=1+c$. For $z\in F\setminus F^p$ and any lift $Z$, the
character of $y^p-y=Z\pi^{-a}$ over $K(\pi^{1/(p^j+1)})$
gives the ordinary form $-c z^{1/p^j}\pi^{-b}\wi\pi$ by
\eqref{eq:atomordinary}. Its Galois closure has elementary abelian
wild image. In this example the original log form lies entirely
in the residue differentials.
\end{example}

\appendix
\section{The refined Artin map in equal characteristic}\label{sec:xiao}

We check the image assertion for the normalization of
\cite[Theorem 2.3.13]{Xiao}, the map appearing in \cite{XZ}.
In equal characteristic $\T_K$ identifies with
$\Om_{\OK/\Fp}\otimes_{\OK}\Fbar$ by \cite[Proposition 1.1.5]{S23}.
For surjectivity it suffices to compare the multisets of forms
on pure ordinary break representations with finite image, using
the same labeling of $\Fp$ by roots of unity. A common sign does
not affect the conclusion.

For finite $p$-basis use the extension in the proof of
\cite[Theorem 2.3.13]{Xiao}, adjoining all $p$-power roots of
$u_i+X_i\pi$ and $X_i$ after Gauss extension and completing.
On geometric forms Xiao's substitution sends $du_i$ to
$-\bar X_i\,d\pi$ and fixes $d\pi$. It is injective on elements
by algebraic independence. This is Saito's tangentially dominant
extension with the variables negated. On the characteristic-form
side \cite[(4.19)--(4.21)]{S23} give the same substitution and
\cite[Corollary 4.2.5]{S23} preserves the ordinary top group.
Over the perfect residue field both constructions are the shifted
refined Swan construction by \cite[Theorems 2.3.13 and 3.4.1]{Xiao}
and \cite[Lemma 4.3]{Ooe}. The geometric hypothesis of Xiao's
comparison there holds using the affine line over that perfect
residue field. Hence the multisets agree back over the original
field.

For infinite $p$-basis use the finite reduction for a fixed
representation of \cite[Definition 2.2.1 and Construction 2.3.3]{Xiao}.
Here are details of the choice of residue basis. Fix a finite
splitting field with residue extension $F'/F$. The kernel of
$\Om_F\otimes_F F'\to\Om_{F'}$ is finite dimensional, as is seen
by adjoining finitely many algebraic generators one at a time.
Keep a finite part of the $p$-basis of $F$ supporting this kernel
and the two multisets of forms. The complementary elements remain
$p$-independent over $(F')^p$ and can be completed to a $p$-basis
of $F'$ by finitely many elements. Thus they may be used for the
common lifts in Xiao's reduction. Adjoin all their compatible
$p$-power roots and complete. The residue field after this extension has
the retained finite $p$-basis, and the substitution on forms is
injective on the retained support. The ordinary weight forms on the
characteristic-form side remain nonzero by functoriality, so
the representation still has pure break. Comparison over the
finite-$p$-basis field gives the assertion. Finally every nonzero
character of an ordinary grade occurs in a pure-break finite-image
representation by induction from the last group of a finite
quotient killing the right limit. Thus the multisets include every
element of the target of Theorem~\ref{main:iso}, as required.

\end{document}